\documentclass[10pt]{article}
\usepackage[ngerman,english]{babel}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,array,longtable,graphicx}
\usepackage{geometry}
\usepackage{microtype}
\allowdisplaybreaks
\usepackage[colorlinks=true,urlcolor=black,linkcolor=black,hyperfootnotes=false]{hyperref}   
\usepackage[user,abspage]{zref}
\makeatletter\@ifpackageloaded{xcolor}{}{\usepackage{xcolor}}\makeatother
\hypersetup{hypertexnames=false,unicode=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,pdftitle={Alfred Clebsch and Paul Gordan, Theorie der Abelschen Functionen (1866): original German text with an English translation},pdfauthor={Alfred Clebsch and Paul Gordan}}
\makeatletter
\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}
\let\Deposit@maketitle\maketitle\let\Deposit@thanks\thanks
\newcommand{\DepositPart}[3]{\clearpage\begingroup\pagenumbering{arabic}\markboth{}{}\setcounter{section}{0}\setcounter{footnote}{0}\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\@ifundefined{c@chapter}{}{\setcounter{chapter}{0}}\global\let\maketitle\Deposit@maketitle\pdfbookmark[0]{#1}{part-#2}\hypertarget{part-#2}{}\zlabel{part-#2}\input{#3}\clearpage\endgroup}
\newcounter{DepositFloat}
\AtBeginEnvironment{longtable}{\stepcounter{DepositFloat}}\AtBeginEnvironment{table}{\stepcounter{DepositFloat}}\AtBeginEnvironment{figure}{\stepcounter{DepositFloat}}
\makeatother
\begin{document}
\pagenumbering{roman}\thispagestyle{empty}\pdfbookmark[0]{Title page}{deposit-title}
\begin{center}
\vspace*{1.6cm}
{\Large Alfred Clebsch and Paul Gordan\par}
\vspace{1.3em}
{\huge Theorie der Abelschen Functionen\par}
\vspace{0.9em}
{\large Leipzig, B.~G.~Teubner, 1866\par}
\vspace{2.2em}
{\large \hyperlink{part-orig}{Part I. Original text (German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par}
\vfill
{\small \textbf{AI-transcribed German text; AI-translated English, under the coordination of Floris Alderliefste.}\par\medskip
Transcription and translation: OpenAI models in ChatGPT and Codex (GPT-5.6 Sol in the Codex sessions), reasoning effort ultra (before 24~October 2026). Comparison of two pages with the scan: Claude Opus~5.5 (Anthropic), effort max, 27~October 2026. This one-document form: Claude Fable~5.2 (Anthropic), effort max.\par\medskip
Clebsch's and Gordan's text is in the public domain. Where any rights exist in the AI-produced transcription, translation, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par\medskip
Hexagon deposit of 15 December 2026. Source files of the edition: \url{https://github.com/KokunoYumeto/paul-gordan}\par}
\end{center}
\clearpage
\pdfbookmark[0]{Contents}{deposit-contents}
\section*{Contents}
\DepositEntry{-1}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text (German)}{part-orig}
\DepositEntry{0}{Erster Abschnitt. Die algebraischen Integrale}{orig-entry-1}
\DepositEntry{0}{Zweiter Abschnitt. Das Abel'sche Theorem}{orig-entry-2}
\DepositEntry{0}{Dritter Abschnitt. Die eindeutigen Transformationen}{orig-entry-3}
\DepositEntry{0}{Vierter Abschnitt. Periodicität}{orig-entry-4}
\DepositEntry{0}{Fünfter Abschnitt. Vertauschung von Parameter und Argument}{orig-entry-5}
\DepositEntry{0}{Sechster Abschnitt. Das Umkehrproblem}{orig-entry-6}
\DepositEntry{0}{Siebenter Abschnitt. Die Function $T_{\xi\eta}$}{orig-entry-7}
\DepositEntry{0}{Achter Abschnitt. Monodromie}{orig-entry-8}
\DepositEntry{0}{Neunter Abschnitt. Die Function $\Theta$}{orig-entry-9}
\DepositEntry{0}{Zehnter Abschnitt. Die Theilung}{orig-entry-10}
\DepositEntry{0}{Elfter Abschnitt. Das erweiterte Umkehrproblem}{orig-entry-11}
\DepositEntry{0}{Zwölfter Abschnitt. Die unendlich vielen Formen der Function $\Theta$}{orig-entry-12}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{First Section. The algebraic integrals}{en-entry-1}
\DepositEntry{0}{Second Section. Abel's theorem}{en-entry-2}
\DepositEntry{0}{Third Section. The one-valued transformations}{en-entry-3}
\DepositEntry{0}{Fourth Section. Periodicity}{en-entry-4}
\DepositEntry{0}{Fifth Section. Interchange of parameter and argument}{en-entry-5}
\DepositEntry{0}{Sixth Section. The inversion problem}{en-entry-6}
\DepositEntry{0}{Seventh Section. The function $T_{\xi\eta}$}{en-entry-7}
\DepositEntry{0}{Eighth Section. Monodromy}{en-entry-8}
\DepositEntry{0}{Ninth Section. The function $\Theta$}{en-entry-9}
\DepositEntry{0}{Tenth Section. Division}{en-entry-10}
\DepositEntry{0}{Eleventh Section. The extended inversion problem}{en-entry-11}
\DepositEntry{0}{Twelfth Section. The infinitely many forms of the function $\Theta$}{en-entry-12}
\clearpage
\pdfbookmark[0]{About this deposit}{deposit-about-bm}\section*{\hypertarget{deposit-about}{}\zlabel{deposit-about}About this deposit}
\subsection*{This book}
Alfred Clebsch and Paul Gordan, \foreignlanguage{ngerman}{\emph{Theorie der Abelschen Functionen}} (Leipzig, B.~G.~Teubner, 1866): the book in which the theory of Abelian functions is built on the algebraic curve and its Abelian integrals, from Abel's theorem through the inversion problem to the theta functions. The deposit holds the whole book: the title pages, the preface, the printed list of misprints, the table of contents and the twelve sections, on the algebraic integrals; Abel's theorem; the one-valued transformations; periodicity; the interchange of parameter and argument; the inversion problem; the function $T_{\xi\eta}$; monodromy; the function $\Theta$; division; the extended inversion problem; and the infinitely many forms of the function $\Theta$.

The deposit gives the book twice, as two parts of one document: Part~I, the German text, and Part~II, an English translation. The contents page of the deposit links to each section in each part, and the PDF's bookmarks lead to the same places. The page breaks of the print are not marked, so page references in the text, and the page numbers of the book's own table of contents, refer to the print of 1866.

\subsection*{Source}
The German text was transcribed from a Google scan of the book.

The scan file is named \texttt{theoriederabels00clebgoog.pdf}.

\subsection*{Who made it}
The transcription and the translation are AI-produced. The German text was transcribed from the scan and translated into English by OpenAI models in ChatGPT and Codex at reasoning effort ultra, before 24~October 2026; the Codex sessions of the Gordan editions (August to October 2026) ran GPT-5.6 Sol. On 27~October 2026 Claude Opus~5.5 (Anthropic) at effort max compared two printed pages with the scan and made the corrections named below. The two files of the edition were joined into this one document, and the deposit was checked and posted, by Claude Fable~5.2 (Anthropic) at effort max on 15~December 2026. The words of the edition were not changed, except that one paragraph break in each language that fell inside a sentence where two printed pages meet is closed, and a doubled word at that place in the English (``In in fact'') is set right.

\subsection*{How it was checked}
The transcription was checked against the scan in installments as it was made, and a last pass over the formulas of the twelfth section corrected several families of misread symbols.

On 27~October 2026 Claude Opus~5.5 at effort max compared printed pages 128 and 238 with the scan. On page 128 it found an integral whose limits were wrong (0 to $\xi$ in place of $\xi$ to $\zeta$, which reversed the sign of the equation), a misspelling and two punctuation marks; these are corrected in both languages. Page 238 agrees with the print, apart from one phrase that the print letter-spaces for emphasis. Errors of this kind are to be expected on other pages: the other pages have not had a second check.

Corrections are welcome through the issues page of the edition, \url{https://github.com/KokunoYumeto/paul-gordan/issues}.

\subsection*{Rights}
Clebsch died in 1872 and Gordan in 1912; the book appeared in 1866 and is in the public domain. The transcription, the translation, the corrections and the typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0~1.0.

\foreignlanguage{ngerman}{\emph{Rechte.} Clebsch starb 1872, Gordan 1912; das Buch erschien 1866 und ist gemeinfrei. Transkription, Übersetzung, Korrekturen und Satz wurden von KI erzeugt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch Rechte von uns bestehen, sind sie unter CC0~1.0 der Gemeinfreiheit gewidmet.}

\clearpage

\DepositPart{Part I. Original text (German)}{orig}{clebsch_gordan_abel_original}
\DepositPart{Part II. English translation}{en}{clebsch_gordan_abel_english}
\end{document}